\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage[round,authoryear]{natbib}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\id}{\mathrm{id}}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\title{Ordered cocycles have amenable limits and exact Ramsey degrees}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\hypersetup{pdftitle={Ordered cocycles have amenable limits and exact Ramsey degrees},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ordered simplex cocycles of degree $r\ge2$ over any countable
abelian group have an amenable homogeneous limit group.
On $s$ vertices the small Ramsey degree is one below $r$;
from $r$ onwards it is $m^{\binom{s-1}{r-1}}$ for groups of
finite order $m$ and infinite otherwise. For finite groups the universal minimal flow consists of the
primitives of the limit cocycle. Extending the binary calculation
of Braunfeld, Jahel and Marimon, we obtain unique ergodicity
and the sharp frequency error of order $N^{-1/2}$ for nontrivial
groups and $s\ge r$ on $N$-vertex targets.
We use Hubi\v{c}ka and Ne\v{s}et\v{r}il's ordered Ramsey theorem,
the expansion theory of Kechris, Pestov and Todorcevic and
Nguyen Van Th\'e, and Moore's convex Ramsey method.
For arbitrary abelian groups, coherent affine primitives determine
exactness of module colimits. Over $\mathbf F_p$ this holds precisely
when $p$ acts bijectively on the group; over the
rationals it holds precisely for torsion groups. The proof uses
Isbell and Mitchell's criterion, the Dold and Kan correspondence
and Segal's realization comparison.
\end{abstract}

\section{What primitives count}

For ordered cocycles on a simplex the small Ramsey degrees depend
only on the number of vertices. Over a finite coefficient group
the degree equals the number of primitives; over an infinite group
it becomes infinite precisely at the first size supporting a
primitive coordinate. For every countable coefficient group the homogeneous limit
has amenable automorphism group, even in the infinite-degree range.
The same expansions determine when colimits preserve injections
of diagrams of modules.

Take an abelian group \(\Lambda\), an integer \(r\ge2\) and nonempty finite
linearly ordered vertex sets. The objects of \(\mathcal A_r(\Lambda)\) are
normalized simplicial \(r\)-cocycles \(c\) on the full simplex; maps are
increasing injections pulling back the labels. For \(P\) in this category,
\(t(P)\) denotes the least \(t\) such that for every finite \(Q\) admitting
\(P\) and every finite number of colors there is a finite \(T\) such that every
coloring of embeddings \(P\to T\) admits an embedding \(e:Q\to T\) with at most
\(t\) colors on all \(e\circ a\), \(a:P\to Q\). If no such number exists, set
\(t(P)=\infty\). Ordered objects are rigid, so there is no automorphism divisor.

Here the $j$-cochains $C^j(\Delta^P;\Lambda)$ are functions on the
$(j+1)$-subsets, read in increasing order. Write
\[
 (\delta b)(x_0,\ldots,x_{j+1})
 =\sum_{i=0}^{j+1}(-1)^ib(x_0,\ldots,\widehat{x_i},\ldots,x_{j+1}).
\]
Thus $\delta^2=0$, and $Z^j=\ker\delta$ is the cocycle group.
We include cocycles for which every label is zero.

\begin{theorem}[The exact small degrees]\label{thm-col-cocycle-degree}
For \(s=|P|\),
\[
 t(P)=
 \begin{cases}
 1 & s<r,\\
 m^{\binom{s-1}{r-1}}&s\ge r,\quad m=|\Lambda|<\infty,\\
 \infty&s\ge r,\quad |\Lambda|=\infty .
 \end{cases}
\]
\end{theorem}
The trivial group has degree one everywhere. The zero-label plateau \(s\le r\)
is \emph{not} a degree-one plateau when \(\Lambda\ne0\): at \(s=r\) there is
only one cocycle, but the degree already equals \(m\) or is infinite. Below
\(r\) the degree always equals one. For finite \(m>1\) the degrees thereafter
strictly increase with \(s\), by Pascal's identity. For infinite groups the
infinite plateau starts at \(r\). Neither countability nor finite generation is
required for this combinatorial result.

A primitive of $c$ is an $(r-1)$-cochain $b$ with $\delta b=c$.
One may count all its possibilities, approximate their distributions
by positive averages, or ask for exact affine weights compatible
with every restriction. These operations impose different conditions.
For example, with $\Lambda=\Q$ the group is amenable, degrees are
infinite from $r$ on, and exactness holds over every finite prime field
but fails over $\Q$. With $\Lambda=\Q/\Z$ there is rational
exactness but no exactness over a finite prime field.
\paragraph{Antecedents.} Our method follows the expansion count of Kechris, Pestov and
Todorcevic \citep[\S10, Propositions~10.1--10.2 and Corollary~10.3,
pp.~54--57]{KechrisPestovTodorcevic}, there for order expansions,
and the more general relational framework of
\citet[Propositions~8--9 and the orbit argument on pp.~15--17]{NVT}.
Here the order is already present and the additional data are the
primitive labels. For $r=2$ and $\Lambda=\F_2$ the cocycle is triangle
parity, and changing a primitive amounts to switching a graph by a
vertex set. Evans, Hubi\v{c}ka, Kone\v{c}n\'y and Ne\v{s}et\v{r}il
\citep[\S7, Proposition~7.1 and Corollary~7.2, pp.~10--11]{EHKN}
force graph representatives by a vertex Ramsey argument credited
there to Folkman. The binary lower bound is an ordered version of
that argument. For higher arities a constant switch can translate
all primitives nontrivially. For infinite groups the finite
switching argument need not apply, and we use characters of the
coefficient group instead. The Ramsey input in both the finite
case and the low-dimensional range is Hubi\v{c}ka and Ne\v{s}et\v{r}il's ordered free-amalgamation theorem
\citep[Corollary~4.2, pp.~50--51]{HubickaNesetril}.

Braunfeld, Jahel and Marimon proved quantitative uniformity
for unordered binary hypergraphings \citep[\S3.4, Theorem~3.35, pp.~30--32]{BJM}. We obtain the optimal
order $N^{-1/2}$ over all finite nontrivial abelian groups,
even allowing arbitrary weights on ordered embeddings in the
lower bound (Theorem~\ref{thm:freq}). The universal minimal
flow is identified by Nguyen Van Th\'e's expansion theorem \citep[Theorem~5, p.~4]{NVT}.

\paragraph{Methods.}
The extension calculation on p.~\pageref{lem-col-primitive-extensions}
is used for the expansion count, the invariant measure
(p.~\pageref{thm:flow}) and the approximate laws in Moore's
convex Ramsey method (p.~\pageref{thm-col-cocycle-amenability}).
The same Ramsey class gives exactness on cochains by Isbell and
Mitchell's criterion (p.~\pageref{lem-col-cochain-exact}).
The Dold and Kan correspondence and Segal's realization theorem
identify the necessary homological test
(p.~\pageref{prop-col-cocycle-homotopy}); to go back from this
test to arbitrary diagrams we lift compatible affine primitives
(p.~\pageref{prop-col-affine-primitives}).

\newpage
\section{Primitive extensions and the degree calculation}

\begin{lemma}[Primitive restrictions and ordered amalgamation]
\label{lem-col-primitive-extensions}
Every cocycle on a nonempty object admits a primitive.
A prescribed primitive on an induced subobject extends.
Both cocycles and primitive expansions admit strong ordered
amalgamation. For a finite group of order $m$, every $s$-point
object has $m^{\binom{s-1}{r-1}}$ primitives.
\end{lemma}
\begin{proof}
An expansion is an arbitrary \((r-1)\)-cochain \(b\) with \(\delta b=c\); thus
it is a labeling of increasing \(r\)-subsets. Coning the simplex to its first
vertex contracts positive degrees, so every \(c\) has a primitive. Concretely,
for a positive-degree cocycle \(z\), let \(u\) on a face avoiding the first
vertex be \(z\) on that vertex prepended to the face, and \(u=0\) on faces
containing it. Then \(\delta u=z\) by the alternating cocycle equation. Given an
embedding \(X\to Y\), a specified primitive \(b_X\) and any initial primitive
\(b_Y\), the difference \(b_X-b_Y|_X\) is a cocycle in positive degree \(r-1\),
hence equals \(\delta u\). Extend \(u\) by zero outside \(X\) and replace
\(b_Y\) by \(b_Y+\delta\widetilde u\). This preserves the reduct and realizes
the restriction. The empty common base requires no adjustment.

For a span with a common ordered induced subobject, take disjoint sets of new
vertices on the two sides and identify only the base. In each open gap between
successive base vertices, and before the first and after the last, keep the two
inherited orders and put the left block first. This defines one linear order
restricting to both given orders, also for gaps empty on either side. For the
empty base concatenate the two orders. Adjust primitives on both sides to agree
on the base; use their labels on internal \(r\)-subsets and zero on subsets
meeting both new blocks. Taking \(\delta\) realizes the two old cocycles
simultaneously. No potentially incompatible prescription is made on mixed
\((r+1)\)-subsets. This is strong ordered amalgamation. The same construction
without the adjustment and coboundary gives ordered free amalgamation for
cochains in a fixed palette containing zero.

Primitives are a torsor under \(Z^{r-1}\). On a nonempty ordered \(s\)-set the
values of a closed \((r-1)\)-cochain on \(r\)-subsets containing the first
vertex can be chosen freely: give the corresponding \((r-1)\)-subsets avoiding
that vertex those values as \(u\), put \(u=0\) elsewhere and take \(\delta u\).
The cocycle equation with that vertex prepended determines all remaining values.
This proves the stated finite count and the uniqueness below \(r\).
\end{proof}

The upper bound makes copies monochromatic one expansion at a
time. For the converse, control a switch on all smaller faces
at once in the finite case; for infinite groups, encode many
different alternating sums in a fixed finite mesh.
\begin{proof}[Proof of Theorem~\ref{thm-col-cocycle-degree}]
\emph{Upper bounds.}
Fix \(Q\) and a primitive expansion \(Q^*\). Use a finite palette consisting of
zero, all labels in \(Q^*\), and those in every expansion of \(P\) occurring in
\(Q^*\). For each nonzero label take a symmetric irreflexive \(r\)-ary relation;
impose at most one such label on each set, and take zero to mean no relation.
This is a finite relational free-amalgamation class before adjoining the linear
order. The ordered Ramsey theorem \citep[Corollary~4.2, pp.~50--51; see also the
Ne\v{s}et\v{r}il--R\"odl form of Theorem~3.21, p.~43]{HubickaNesetril} applies.
No closure of the palette under summation is needed, since the reduct has labels
in the entire group. List the finitely many induced expansion types of \(P\) in
\(Q^*\). Starting with \(Q^*\), successively build Ramsey targets for each
listed type and the given number of colors. From the last target, forget
primitives by taking the coboundary. Write $\mathcal B_{r-1}(\Lambda)$ for the
category of such cochains with increasing label-preserving embeddings. A
coloring of reduct embeddings pulls back to every listed cochain type. Working
inward in reverse order yields a single \(Q^*\)-copy on which each listed type
is monochromatic; further restriction preserves earlier constancies. Hence at
most the number of types occurs. This gives the finite upper bound and gives one
for \(s<r\) even with an infinite group. The target is chosen before seeing the
coloring.

\emph{Finite coefficients.}
The lower bound one is automatic. Let \(m>1\) and \(s\ge r\). Form a cochain
\(X^*\) by the ordered disjoint union of one tagged copy of each expansion of
\(P\), with crossing labels zero. On \(r-1\) vertices there is only one cochain
object, so the same ordered cochain Ramsey theorem gives a finite \(Y^*\) such
that every \(m\)-coloring of its \((r-1)\)-element subsets has a homogeneous
\(X^*\)-copy. Let \(Q\) be its cocycle reduct. For any \(T\) choose a primitive
\(b_T\); color a \(P\)-embedding by its pulled-back primitive. For any \(e:Q\to
T\),
\[
 e^*b_T=b_Y+\delta u,\qquad u\in C^{r-2}(\Delta^Q;\Lambda),
\]
by the positive-degree contraction. Color the \((r-1)\)-subsets by their
\(u\)-values. On a homogeneous \(X^*\)-copy, let the common value be \(a\).
There \(\delta u\) is the constant \(r\)-face function with value
\(\sum_{i=0}^{r-1}(-1)^i a\), equal to zero when \(r\) is even and \(a\) when
\(r\) is odd. In the latter case this constant cochain is closed, since the next
alternating sum has even length. Consequently the induced change translates
\emph{all} tagged primitives by the same closed cochain on \(P\), permuting
them. Every \(Q\)-copy sees every primitive color. Ignoring the odd-\(r\)
translation would give an invalid proof. This argument proves the expansion
property, not just the existence of many admissible expansions of \(P\).

\emph{Infinite coefficients.}
Fix \(d\ge1\), and first take the unique ordered \(r\)-vertex object. Choose
\(d^{r+1}+1\) distinct elements \(\lambda_j\in\Lambda\). On a concatenation of
disjoint ordered \((r+1)\)-vertex blocks choose \(b\) equal to \(\lambda_j\) on
face zero of block \(j\) and zero on all other \(r\)-subsets. Put \(c_Q=\delta
b\); its value on each designated block is exactly \(\lambda_j\). The mixed
labels are whatever this formula gives.

We separate several target values at once by characters and a
fine mesh on a torus.
Choose finitely many homomorphisms to \(\mathbb T=\mathbb R/\mathbb Z\)
separating the chosen elements jointly: one per nonzero difference suffices. On
the cyclic subgroup of a difference choose any character nonzero on the
generator and extend, using divisibility of the circle. Explicitly, for an
extension across \(x\), if no positive multiple lies in the old subgroup choose
its value freely, and otherwise divide the prescribed value of the least
positive such multiple by its index. This defines a consistent extension; the
maximal extension principle gives a character on the group. Let \(\chi\) be the
product character. In the finite-dimensional torus with the supremum circle
metric, the chosen images have minimum separation \(\Delta>0\). Partition the
torus into finitely many cells of diameter strictly less than \(\Delta/(r+1)\)
using sufficiently fine half-open cubes.

In each \(T\) choose a primitive \(b_T\) and color every \(r\)-set by the cell
of \(\chi(b_T)\). If a \(Q\)-embedding had at most \(d\) colors, two designated
blocks would have identical ordered lists of \(r+1\) face colors. By translation
invariance and the triangle inequality, the character images of the two
alternating sums would then differ by distance strictly less than \(\Delta\),
contrary to their prescribed values. The number of mesh colors depends on
\(d,r,\Lambda\) and the chosen elements but not on \(T\). This handles divisible
torsion groups and uniquely divisible groups as well as groups with many finite
quotients.

For any given larger \(P\), fix its first \(r\) vertices. Successively attach an
ordered copy of \(P\) to each \(r\)-subset of the original \(Q\) by identifying
just those first vertices, in order, with that subset. These subobjects carry
the same zero cocycle. The gap-by-gap ordered primitive amalgam above preserves
all previous copies; the finite iteration gives \(Q'\). Color any
\(P\)-embedding by the cell assigned to its designated \(r\)-subset. The colors
inside any \(Q'\)-copy include those on all \(r\)-subsets of its original \(Q\),
hence more than \(d\). This proves the infinite plateau for every \(P\), not
merely one obstruction at each size.
\end{proof}

\section{Uniformity has an optimal rate}\label{sec:freq}

For finite coefficients the lower bound on degrees has a quantitative
form. For a probability $\nu$ on embeddings $e:P\to Q$ and a
primitive $b$ of $Q$, consider the distribution of $e^*b$.
The discrepancy $D(P,Q,\nu)$ is the maximum, over $b$ and
primitives $b_0$ of $P$, of
\[
 \left|\Pr_\nu\{e^*b=b_0\}-1/t(P)\right|.
\]
Both choices must be made \emph{after} fixing $\nu$.

\begin{theorem}\label{thm:freq}
Let $1<m=|\Lambda|<\infty$ and fix $P$ on $s\ge r$ vertices.
For all sufficiently large $N$ there exists an $N$-vertex $Q$
for which the uniform law on embeddings has
$D(P,Q,\nu)\le C/\sqrt N$. Conversely every $N$-vertex $Q$
admitting $P$ and every probability on its $P$-embeddings have
$D(P,Q,\nu)\ge c/\sqrt N$, with $C,c>0$ depending only on
$s,r,m$. If $s<r$ or $m=1$ the discrepancy is zero.
\end{theorem}

For the upper bound we use the switching and concentration
argument of \citet[\S3.4, Theorem~3.35, pp.~30--32]{BJM}.
They treat unordered binary hypergraphings, with their parity
reduct complemented for odd $r$ relative to our convention,
and give $O(\sqrt{\log N/N})$. We count ordered copies,
allow group labels and choose a larger constant in the union
bound. The lower bound must survive arbitrary weights on
embeddings. A character detects the bias on just one face.
First isolate tuples crossing a partition by varying constant
switches, then optimize one family of switches against the others.

\begin{proof}
Give each $r$-set an independent uniform label, obtaining a
cochain $b$; take $Q$ to have cocycle $\delta b$. For every
fixed closed cochain $z$ and every primitive $b_0$ on $P$, the
fraction of increasing injections of the underlying sets taking
$b+z$ back to $b_0$ has expectation $\rho=m^{-\binom{s}{r}}$.
One coordinate changes it by at most
$\binom{N-r}{s-r}/\binom Ns=\binom sr/\binom Nr$.
McDiarmid's inequality in the form of
\citet[Theorem~2.3, p.~8]{AKL} gives probability at most
\[
 2\exp\left(-2h^2\binom Nr/\binom sr^2\right)
\]
of an error exceeding $h$. There are
$t(P)m^{\binom{N-1}{r-1}}$ tests by the primitive count.
For $h=K/\sqrt N$ with fixed $K$ sufficiently large, their
total failure probability tends to zero. The sum over $b_0$
of the measured fractions is exactly the proportion of cocycle
embeddings, at least $t(P)(\rho-h)$. Division proves the upper
bound.

The order of the lower bound also follows by applying the
influence inequality of \citet[Theorem~3.1, pp.~3--4]{BB}
to a polynomial on the face signs, as explained after the proof.
We give a direct argument with an explicit constant.

For the converse, choose a nontrivial character $\chi$ of
$\Lambda$ into the unit circle and write $U=\chi(\Lambda)$.
Take one primitive $b$ of $Q$. Let $w_E$ be the probability
that the first $r$ vertices of $P$ map onto the $r$-set $E$.
We claim
\begin{equation}\label{eq:bias}
 \max_u\left|\sum_E w_E\chi\bigl(b(E)+\delta u(E)\bigr)\right|
 \ \ge\ c_r N^{-1/2},
 \qquad u\in C^{r-2}(\Delta^Q;\Lambda).
\end{equation}
Uniform primitives on $P$ have a uniform first coordinate by
Lemma~\ref{lem-col-primitive-extensions}, hence character mean
zero. The left side is therefore at most $t(P)D(P,Q,\nu)$.

Color vertices independently uniformly in $\{1,\ldots,r\}$.
Fix a coloring for which sets whose increasing color word is
$1,\ldots,r$ have total weight at least $r^{-r}$, by expectation.
A face $H$ is of type $i$ if its increasing color word is this
word with $i$ deleted. On each such face prescribe
$\chi(u(H))=z_i x_H$ with $z_i,x_H\in U$; elsewhere use $u=0$.
These prescriptions lift independently.

Take the coefficient of $\prod_i z_i^{(-1)^{i-1}}$ by averaging
against its conjugate on $U^r$. Its modulus is bounded by the
maximum in \eqref{eq:bias}. Every surviving edge must have a
face of each type and therefore exactly one of each. Its colors
are all distinct. For $r\ge3$ the deletions see every pair, so
the word is increasing. For $r=2$ the reverse order survives
only if $|U|=2$, in which case inverse phases coincide.
Absorbing the fixed exponents into the free $x_H$, the retained
sum is
\[
 \sum_{E\ \mathrm{retained}} w_E\chi(b(E))\prod_i x_{H_i},
 \qquad \sum_{E\ \mathrm{retained}} w_E\ge r^{-r},
\]
where $H_i$ denotes the face of type $i$.

The next step generalizes the random column and optimized row
shifts of \citet[Part~I, pp.~165--167]{Shift} for sign matrices.
Choose the $x_H$ outside type $r$ independently uniformly in $U$.
For fixed $H_r=H$, write $Z_H$ for the coefficient of $x_H$.
Different completions of $H$ use disjoint sets of the chosen
variables, so their phases are independent, uniform and centered.
Put $v_H=\sum_{E:H_r=H}w_E^2$ on retained edges. Then
$\mathbb E|Z_H|^2=v_H$ and $\mathbb E|Z_H|^4\le3v_H^2$:
in the fourth moment every surviving index appears at least twice.
H\"older gives $\mathbb E|Z_H|\ge\sqrt{v_H/3}$.
Since at most $N$ completions occur,
$\sqrt{v_H}\ge N^{-1/2}\sum_{E:H_r=H}w_E$.

Fix a choice attaining at least this summed expectation. Choose
each remaining phase so the real part of $x_H Z_H$ is at least
$|Z_H|/2$: for $|U|\ge3$ use the nearest rotation, while for
$|U|=2$ the coefficients are real. This proves \eqref{eq:bias}
with $c_r=1/(2\sqrt3\,r^r)$ and hence the lower bound.
\end{proof}

\paragraph{The influence argument.}
To see precisely the connection with \citet[Theorem~3.1]{BB},
form the homogeneous multilinear polynomial on face signs
\[
 p(y)=\sum_E w_E\chi(b(E))\prod_{H\subset E,\,|H|=r-1}y_H .
\]
For each fixed sign vector, draw independent phases in $U$ of
means $y_H/2$, possible since the real segment $[-1/2,1/2]$
lies in its convex hull. The inverses have the same means,
so the expected sum in \eqref{eq:bias} is $2^{-r}p(y)$.
At a face $H$, its half-difference under a sign flip has mean
absolute value at least $(\sum_{E\supset H}w_E^2)^{1/2}/\sqrt3$
under uniform signs: after removing $y_H$ the same independent
products and moment estimate apply. Summing gives at least
$r/\sqrt{3N}$. The cited theorem on real and imaginary parts
bounds the sum by $O_r(\|p\|_\infty)$. Thus the power of $N$
is already accessible through that general inequality; the
deletion-word argument gives it directly for the switching laws.

\section{The homogeneous group}

Suppose now that $\Lambda$ is countable. Label types on every
finite set form a countable family. The induced subobject property,
joint embedding and strong ordered amalgamation therefore yield
countable homogeneous limits for both classes, by Fra\"iss\'e's
method \citep[\S8, Theorem~VI, pp.~383--385]{Fraisse};
for the countably many types formulation see
\citet[Theorem~3.1, p.~34]{HubickaNesetril}. Concretely, enumerate
all finite extension requests over every finite stage and satisfy
each later by the specified ordered amalgam. Taking unions gives
the extension property; back-and-forth over successive points
then gives homogeneity and uniqueness. Let $M$ be the cocycle
limit, $G=\Aut M$ with the topology of pointwise convergence.

\begin{corollary}\label{cor-col-degree-subgroup}
The group $G$ has a co-precompact extremely amenable subgroup if
and only if $\Lambda$ is finite. In that case there is one with
exactly $t(P)$ orbits on the embeddings of each finite $P$.
\end{corollary}
\begin{proof}
For all countable coefficients the homogeneous cochain limit has cocycle reduct the
homogeneous cocycle limit: any finite reduct extension first admits a compatible
primitive and then embeds over the base by the cochain extension property. Its
cochain automorphism group \(H\le G\) is extremely amenable by the ordered
Ramsey theorem (each pair uses a finite palette) and \citet[Theorems~4.7--4.8, p.~25]{KechrisPestovTodorcevic}. Its
orbits on embeddings of \(P\) are exactly the possible restricted primitives, by
homogeneity and richness. There are as many orbits as primitives, including for infinite groups.
Finiteness of the orbit count for every finite \(P\) is
the double-coset criterion for co-precompactness: if \(V\) fixes a copy of
\(P\), the orbits on \(G/V\) are \(H\backslash G/V\); inversion gives
\(V\backslash G/H\), and the \(V\) form an identity basis.

Conversely, for infinite \(\Lambda\), a co-precompact extremely amenable \(H\le
G\) would have a finite number \(d\) of orbits on embeddings of the \(r\)-vertex
object into the limit. Use the obstruction \(Q\) for that \(d\). The product
space of finite-palette colorings of the limit embeddings is compact, with
continuous shift action. The requirement of more than \(d\) colors on every
\(Q\)-copy is closed and \(G\)-invariant, and nonempty by compactness: every
finite list of such copies lies in a finite induced object admitting an
obstruction coloring, extended arbitrarily outside. An \(H\)-fixed coloring in
this closed subspace would be constant on each orbit, a contradiction. Thus
co-precompact extremely amenable subgroups exist precisely for finite
\(\Lambda\) in the countable case.
\end{proof}

\begin{theorem}\label{thm:flow}
If $\Lambda$ is finite, the universal minimal flow of $G$ is
the space of all primitives of the limit cocycle with its product
topology. It admits a unique invariant probability, uniform on
the primitives of each finite subobject. If $\Lambda$ is countably
infinite, no invariant probability on the space of primitives
with discrete coordinate labels exists.
\end{theorem}

A minimal flow is a nonempty compact $G$-space in which every
orbit is dense; the universal one maps equivariantly onto every
minimal flow. We use the expansion property for minimality and
then obtain the probability by finite restrictions.

\begin{proof}
For finite $\Lambda$ the cocycle equations cut out a closed
space in a product of finite sets. Every finite restriction of
a global primitive occurs in the homogeneous cochain expansion;
a reduct automorphism moves this occurrence to the given copy.
Thus the space is the orbit closure of that expansion. It is
precompact over the reduct, has the expansion property by the
finite switching proof of Theorem~\ref{thm-col-cocycle-degree},
and is Ramsey with rigid finite structures. By
\citet[Theorem~5, p.~4]{NVT} this is the universal minimal flow.
Uniform laws on finite primitive sets are compatible, since
restriction is a surjection of torsors with equal fibers. They
give an invariant probability by taking the inverse limit.
For any invariant probability the chance of seeing a chosen
primitive of $P$ is the same on every embedding. Average this
identity over the embeddings into a copy of $Q$ from
Theorem~\ref{thm:freq} inside the limit. Conditional on the
primitive on $Q$, the averaged indicator differs from $1/t(P)$
by at most $C/\sqrt N$. Let $N$ grow. This proves uniqueness
by the finite cylinders, as in \citet[Lemma~2.1, p.~8]{AKL}.

For infinite countable $\Lambda$ every increasing $r$-tuple
would have the same marginal law by homogeneity. Choose a finite
$W\subset\Lambda$ of mass greater than $r/(r+1)$. Every
$\lambda\in\Lambda$ occurs on an $(r+1)$-tuple. With positive
probability all $r+1$ faces there have labels in $W$, by the union
bound. Hence every $\lambda$ lies in the same finite alternating
sum of copies of $W$, an impossibility.
\end{proof}

\section{Amenability without a finiteness restriction}

Write $A=\mathcal A_r(\Lambda)$ and $G_P$ for the pointwise
stabilizer of a finite subobject $P$ of the limit. Amenability means that every continuous action on a nonempty compact
Hausdorff space has an invariant probability, and extreme amenability
asks for a fixed point. For a measure
on embeddings of $Q$, composition on the right by $a:P\to Q$
denotes pushforward to embeddings of $P$. We write $\|\cdot\|_1$
for the sum of absolute masses, with no factor $1/2$.

We say that $A$ has the \emph{approximate positive equalization
property} if for every finite family $a_0,\ldots,a_k:P\to Q$ and
every $\epsilon>0$ there is a finitely supported probability vector
$\nu$ on $A(Q,C)$, for some $C$, such that
\begin{equation}\label{eq-col-positive-equalization}
 \sum_{i=1}^k\|\nu a_i-\nu a_0\|_1<\epsilon.
\end{equation}

The approximate equalization criterion is the positive version
of the convex Ramsey method of Moore
\citep[Theorem~6.1 and Remark~6.2, pp.~13--14 of the preprint]{Moore}
with the equivalence of (5) and (6) credited there to Tsankov;
compare \citet[Lemma~3.4]{PriorAmen}.  The key point is to approximate equality
of the \emph{distributions} of primitives before using the Ramsey
property, rather than to seek a single primitive pulling back
equally along all the embeddings.

\begin{theorem}[Amenability of cocycle limits]
\label{thm-col-cocycle-amenability}
For every abelian group $\Lambda$ and $r\ge2$, every finite
parallel family admits the positive approximation
\eqref{eq-col-positive-equalization}. For countable $\Lambda$
the automorphism group of the homogeneous cocycle limit is amenable.
\end{theorem}
\begin{proof}
Use $d$ also for the coboundary in this proof, to distinguish it
from the positive error $\delta$. Fix $a_0,\ldots,a_k:P\to Q$, with $k\ge1$ and tolerance $\epsilon>0$. Choose a primitive
$b\in C^{r-1}(\Delta^Q;\Lambda)$ of the target cocycle and put
$b_i=a_i^*b$. All $b_i$ have the same coboundary. Since
$r-1>0$, there are cochains
$q_i\in C^{r-2}(\Delta^P;\Lambda)$ with
$b_i-b_0=dq_i$.

For any finite $T\subseteq\Lambda$ and any $\delta>0$, there
is a finitely supported rational probability $\nu$ on $\Lambda$
with $\|\tau_u\nu-\nu\|_1<\delta$ for every $u\in T$.
Indeed, choose generators of the subgroup generated by $T$ and
express the elements of $T$ as images of finitely many vectors in
$\Z^d$. Push forward the uniform distribution on
$[-N,N]^d\cap\Z^d$. For each of these finitely many translations,
the proportion of the box changed tends to zero as $N$ grows.
Pushforward cannot increase the $\ell^1$ distance. This argument
also includes finite subgroups and the zero group.

Apply this construction to all coordinates of the $q_i$, with
error $\delta/\max(1,\binom{|P|}{r-1})$. Choose independently
one coordinate with law $\nu$ on each $(r-1)$-element subset of
$Q$, obtaining a random $(r-2)$-cochain $u$. Let $\mu$ be the
finite probability distribution of $b+du$ on the primitives of
the cocycle on $Q$. Its restriction along $a_i$ has distribution
\[
 \mu_i=\operatorname{law}(b_i+d(a_i^*u)).
\]
Every $a_i^*u$ has the same product distribution. Replacing
$b_i$ by $b_0+dq_i$ translates that product by $q_i$ before
applying $d$. The telescoping estimate for products of probability
measures, followed by contraction under pushforward, gives
\begin{equation}\label{eq-col-primitive-approximation}
 \|\mu_i-\mu_0\|_1<\delta.
\end{equation}
If there are no coordinates, the distributions are point masses
and the same assertion holds with zero error.

Expand each $(Q,c_Q)$ in the finite support of $\mu$ by its
chosen primitive. These are objects of the ordered cochain category
$\mathcal B_{r-1}(\Lambda)$. They jointly embed in a finite
cochain object $X^*$; denote the embeddings by $j_b$.
Only finitely many primitive expansions of $P$ occur among
$a_i^*b$. The finite-palette Ramsey argument in the proof of
Theorem~\ref{thm-col-cocycle-degree} gives the following simultaneous
form, with $Y$ the cocycle reduct of $Y^*$. For any fixed positive integer $l$ and $\eta>0$, there is a finite
cochain target $Y^*$ such that any $l$ functions
$f_j:A(P,Y)\to[0,1]$ admit an embedding $g:X^*\to Y^*$ on
which each $f_j$ oscillates by less than $\eta$ on embeddings
of each of those expanded $P$-types. To see the quantifiers,
partition $[0,1]$ into finitely many intervals of length less
than $\eta$, color by the $l$ interval indices, and apply the
Ramsey theorem successively to the finite list of types. Its
iterated target is chosen before the functions.

For these functions put
\[
 \beta=\sum_b\mu(b)[g j_b]\in\R[A(Q,Y)].
\]
This is a probability on embeddings. For each expanded $P$-type
choose one value of $f_j$ on its copies inside $gX^*$. Replacing
the values on all such copies by the chosen value changes either
expectation by less than $\eta$. Equation
\eqref{eq-col-primitive-approximation} then gives
\[
 |(\beta a_i)(f_j)-(\beta a_0)(f_j)|<2\eta+\delta.
\]
Take $l=k$. For arbitrary functions
$\lambda_i:A(P,Y)\to[-1,1]$, apply this assertion to
$f_i=(1+\lambda_i)/2$.
It follows that for each such tuple of functions there is a
probability $\beta$ with
\[
 \sum_{i=1}^k(\beta a_i-\beta a_0)(\lambda_i)<2k(2\eta+\delta).
\]
The vectors $(\beta a_i-\beta a_0)_{1\le i\le k}$ form a compact
convex set in a finite-dimensional real space. If it missed the
open $\ell^1$-ball of radius $2k(2\eta+\delta)$ at zero, separation
from the ball would give a tuple of functions of supremum norm
at most one violating the displayed inequality for every $\beta$.
Thus one $\beta$ works in $\ell^1$ for every coordinate with total
error below this radius. Choose $\eta,\delta$ so that the radius
is less than $\epsilon$. This proves
\eqref{eq-col-positive-equalization}.

If $\Lambda$ is countable the finite nonempty substructures
of the limit are cofinal among finite subsets, all embeddings
extend to automorphisms, and their pointwise stabilizers form
a neighborhood basis. In applying the group criterion include
the empty substructure as well: every parallel family from it
already has identical composites. The estimate just proved is therefore
the positive equalization condition of \citet[Lemma~3.4]{PriorAmen}
and gives amenability. Equivalently use the implication (5) to
(6) in \citet[Theorem~6.1]{Moore}.
\end{proof}

\section{When colimits preserve injections}\label{sec:exact}

A category is $R$-exact if the colimit of covariant left
$R$-module diagrams preserves monomorphisms. The classifying
space $BA$ of a category is the realization of its nerve.

\begin{theorem}\label{thm-col-coefficients}
For any abelian group $\Lambda$ and $r\ge2$,
$B\mathcal A_r(\Lambda)\simeq K(\Lambda,r)$. The category
is $\F_p$-exact exactly when multiplication by $p$ on $\Lambda$
is bijective, $\Q$-exact exactly when $\Lambda$ is torsion, and
$\Z$-exact exactly when $\Lambda=0$.
For any nonzero associative unital ring $R$, it is $R$-exact
precisely under these two requirements:
\begin{enumerate}
\item each prime not invertible in $R$ acts bijectively on $\Lambda$;
\item if $\operatorname{char}R=0$, then $\Lambda$ is torsion.
\end{enumerate}
\end{theorem}

The bar test gives necessary conditions by using only the
constant diagram. To recover exactness for every diagram,
lift a cocycle to a finite affine combination of primitives
compatibly on every face. This makes its colimit a retract
of a cochain colimit, where the Ramsey argument applies.
The distinction is essential even for $\Lambda=\Q$: a uniform
probability on an infinite set of primitives is not available.

\subsection{The homotopy type}

Write $[n]=\{0<\cdots<n\}$ and let
$K^r_n=Z^r(\Delta^n;\Lambda)$ be the group of normalized
alternating $r$-cocycles on the full simplex. Every monotone map
acts by pullback, assigning zero to repeated vertices. Pullback
commutes with the cochain differential, so $K^r$ is a simplicial
abelian group. The category $\mathcal A_r(\Lambda)$ is its
category of injective simplices, including labels which are
simplicially degenerate.

\begin{proposition}[The cocycle homotopy type]\label{prop-col-cocycle-homotopy}
For $r\geq2$, one has
$B\mathcal A_r(\Lambda)\simeq K(\Lambda,r)$.
If $\Lambda$ is countable, the category is countable, nonempty
and connected, and has finite hom-sets.
\end{proposition}
Use normalized chains to identify the simplicial abelian group,
then subdivision to account for the restriction to injections.
\begin{proof}
Use the normalization
$N_nK^r=\bigcap_{i=1}^n\ker d_i$, with differential $d_0$.
There are no $r$-cochains in dimensions less than $r$.
In dimension $r$, the value on the whole simplex identifies
$N_rK^r$ with $\Lambda$. If $n\geq r+2$, every $(r+1)$-set
of vertices omits a positive vertex, so a cocycle in $N_nK^r$
vanishes on every such set. If $n=r+1$, all face values except
possibly that on $(1,\ldots,r+1)$ vanish; the cocycle equation
on $(0,\ldots,r+1)$ kills that last value. Hence
$N_*K^r=\Lambda[r]$. The homotopy groups of a simplicial
abelian group are the homology of this normalization by the Dold--Kan correspondence
\citep[Example~2.15, pp.~15--16, and Theorem~4.1, pp.~21--22]{GoerssSchemmerhorn},
so $|K^r|\simeq K(\Lambda,r)$.

For any simplicial set $X$, the nerve of its injective simplex
category realizes to its fat realization after barycentric
subdivision. Explicitly, a chain of strict injections into a
final labeled simplex determines a flag of nonempty subsets of
its vertices. Deleting a member of the chain deletes that flag
member; deleting the final member passes to the corresponding
labeled face. The barycentric homeomorphisms therefore glue over
all face incidences. Distinct faces with the same label remain
distinct incidences, as required in the fat realization.
Discrete simplicial spaces are good: every degeneracy is a split
injection and hence a closed cofibration. The fat-to-ordinary
realization comparison is consequently a homotopy equivalence
\citep[Appendix~A, Proposition~A.1(iv), p.~308, and Definition~A.4 and Lemma~A.5, pp.~309--310]{Segal}. Apply this to $X=K^r$.

For each fixed $n$, the label set is a subgroup of a finite
power of $\Lambda$, so countability follows. Each hom-set is a
subset of the finite set of increasing injections. The unique
singleton object maps to every object by each choice of vertex,
proving nonemptiness and connectedness.
\end{proof}

\begin{proposition}[Necessary coefficient conditions]\label{prop-col-cocycle-necessary}
If $\mathcal A_r(\Lambda)$ is $\F_p$-exact, multiplication by
$p$ on $\Lambda$ is bijective. Rational exactness implies that
$\Lambda$ is torsion; integral exactness implies $\Lambda=0$.
\end{proposition}
\begin{proof}
The bar resolution identifies the derived colimits of the constant
diagram with $H_*(B\mathcal A_r(\Lambda);R)$. Exactness forces
the positive groups to vanish. By
Proposition~\ref{prop-col-cocycle-homotopy} and the Hurewicz
theorem \citep[Theorem~4.32, pp.~366--367]{Hatcher}, the first positive integral
homology is $H_r=\Lambda$, and $H_i=0$ for $0<i<r$.
The universal coefficient sequence in degree $r$ gives
$H_r(-;\F_p)=\Lambda/p\Lambda$, while the sequence in degree
$r+1$ surjects onto $\operatorname{Tor}_1^{\Z}(\Lambda,\F_p)
=\Lambda[p]$. Both must vanish. Over $\Q$, the same argument
gives $\Lambda\otimes\Q=0$, which means that every element of
$\Lambda$ is torsion. Over $\Z$, it gives $\Lambda=0$.
These coefficient sequences require no finite-generation hypothesis:
in the free integral nerve chain complex, split
$C_n\twoheadrightarrow B_{n-1}$, tensor with the coefficient
group, and use $0\to B_{n-1}\to Z_{n-1}\to H_{n-1}\to0$.
\end{proof}

\subsection{Exactness of cochains and acyclicity of cocycle fibers}

Let $\mathcal B_{r-1}(\Lambda)$ be the category of nonempty
finite ordered sets with an arbitrary $(r-1)$-cochain, with
increasing injections preserving its values. There is no cocycle
condition on these objects.

\begin{lemma}[Exact cochain categories]\label{lem-col-cochain-exact}
For every abelian group $\Lambda$, the category
$\mathcal B_{r-1}(\Lambda)$ is exact over every ring.
\end{lemma}
\begin{proof}
The finite-palette argument on p.~\pageref{lem-col-primitive-extensions}
makes the cochain category Ramsey even for arbitrary $\Lambda$:
each pair of finite cochains uses a finite joint palette and
one may add zero. Hom sets are finite and free amalgamation
gives a commuting square on every span. Integral exactness
follows by the integral Ramsey equalizer
\citep[Lemma~4.1, pp.~6--7]{Binary} and the Isbell--Mitchell
criterion \citep{IM} in \citet[A.3, Theorem~{[4]}(iii),
pp.~369--370]{AKR}. Forgetting scalars proves the assertion.
\end{proof}

Put $E^{m-1}_n=C^{m-1}(\Delta^n;\Lambda)$. For $m\geq2$,
the simplex contraction gives a degreewise exact sequence of
simplicial abelian groups
\begin{equation}\label{eq-col-cocycle-torsor}
 0\longrightarrow K^{m-1}\longrightarrow E^{m-1}
 \xrightarrow{\delta}K^m\longrightarrow0.
\end{equation}
The underlying simplicial set of $E^{m-1}$ is contractible.
An extra degeneracy inserts a new least vertex, keeps the old
cochain on the remaining vertices, and gives value zero to tuples
containing the new vertex. It satisfies
$d_0s_{-1}=\id$ and $d_{i+1}s_{-1}=s_{-1}d_i$, with the
corresponding degeneracy identities. It contracts its augmented
free chain complex.

\begin{lemma}[Acyclic lower cocycle spaces]\label{lem-col-cocycle-acyclic}
For every $m\geq1$, the simplicial set $K^m$ is connected and
has zero positive homology over $\F_p$ if multiplication by $p$
on $\Lambda$ is bijective. It has zero positive rational homology
if $\Lambda$ is torsion.
\end{lemma}
The group nerve gives the base case. In higher degrees the
space of cochains is contractible and the simplicial fibers
are translates of the preceding cocycle group; a double complex
lets us use this without choosing compatible origins.
\begin{proof}
For $m=1$, a cocycle is determined by its consecutive edge values,
and the simplicial set is the group nerve $B\Lambda$. Suppose
first that $\Lambda$ is uniquely $p$-divisible. For a finitely
generated subgroup $H$, its subgroup
$H[1/p]=\bigcup_{j\geq0}p^{-j}H$ is the direct limit of $H$
under multiplication by $p$. Write $H=\Z^d\oplus T$, with
$T$ finite of order prime to $p$. Averaging over $T$ splits the
augmentation of $\F_p[T]$, so its trivial module is projective
and $H_i(BT;\F_p)=0$ for $i>0$. The torus model gives
$H_i(B\Z^d;\F_p)=\bigwedge^i\F_p^d$, and multiplication
by $p$ acts there by $p^i$. The field K\"unneth formula shows
that the transition map on $H_i(BH;\F_p)$ is zero for $i>0$.
Group bar chains commute with filtered direct limits: every chain
has finite tuple support. Exactness of filtered colimits therefore
gives $H_i(BH[1/p];\F_p)=0$ for $i>0$. Taking the directed
union over finitely generated $H$ proves the assertion for
$B\Lambda$. If $\Lambda$ is torsion, it is the union of its
finite subgroups, and the same averaging argument over $\Q$
proves rational acyclicity.

For the induction, abbreviate the three terms of
\eqref{eq-col-cocycle-torsor} to $G,E,K$. Form the bisimplicial
set $X_{s,t}=E_t\times_{K_t}\cdots\times_{K_t}E_t$ with
$s+1$ factors, with horizontal faces omitting factors and
degeneracies repeating them. For fixed $t$, each fiber over
$c\in K_t$ is the nerve of the indiscrete groupoid of its
nonempty set of primitives; prepending a primitive contracts it.
The horizontal-first spectral sequence of the free double chain
complex consequently computes $H_*(K;k)$.

Vertically, subtraction of the first factor identifies
$X_{s,\bullet}$ with $E\times G^s$ as a simplicial set.
By induction $G$ is connected and $k$-acyclic, and the extra
degeneracy contracts $E$. Field K\"unneth therefore leaves only
the degree-zero row in the vertical-first spectral sequence.
Every term of that row is $k$ and every face is the identity;
its homology is $k$ in degree zero and zero otherwise. The total
complex is $k$-acyclic, proving the induction. Both spectral
sequences are first quadrant, so every total degree uses finitely
many bidegrees. The normalized-chain, Eilenberg--Zilber and
K\"unneth statements used here may be found in
\citet[Theorem~15.4, pp.~20--21]{JardineGroups} and
\citet[Lemma~25.1 and Theorems~26.1 and~27.2, pp.~14--15, 23--25, 39--40]{JardineDouble}.
\end{proof}

\subsection{Compatible finite affine primitives}

The next construction is the point at which the positive
characteristic case includes nontorsion groups.

\begin{proposition}[Affine primitives]\label{prop-col-affine-primitives}
Let $k$ be a field and suppose $K^{r-1}$ is connected and
$k$-acyclic. For every $c\in K^r_n$, there is a finite sum
\[
 s(c)=\sum_{\delta b=c}a_b[b],\qquad \sum_ba_b=1,
\]
such that $\theta_*s(c)=s(\theta^*c)$ for every monotone map
$\theta:[m]\to[n]$.
\end{proposition}
The weights on each simplex form an affine copy of a fixed
simplicial vector space. Vanishing reduced homology supplies
the last face after the other faces have been corrected.
\begin{proof}
Write $E=E^{r-1}$, $G=K^{r-1}$, $K=K^r$ and
$P(c)=\{b\in E_n:\delta b=c\}$. This is a nonempty torsor
for $G_n$. Define a simplicial set $D\to K$ by
\[
 D_n=\coprod_{c\in K_n}\{z\in k[P(c)]:\eps z=1\}.
\]
The free vector spaces here consist of finite sums. Pullback
pushes coefficients forward, adding them when distinct primitives
have the same restriction; it preserves augmentation.

This map trivializes over every simplex. For $c:\Delta[n]\to K$,
choose one primitive $b$. At an $m$-simplex
$\theta:[m]\to[n]$, the formula
\[
 (\theta,\sum_g a_g[g])\longmapsto
 (\theta,\sum_g a_g[\theta^*b+g])
\]
identifies $\Delta[n]\times k[G]_1$ with
$\Delta[n]\times_KD$, where $k[G]_1$ denotes augmentation-one
elements. Subtracting $\theta^*b$ gives its inverse. For every
$\alpha:[l]\to[m]$, pullback of $\theta^*b+g$ is
$(\theta\alpha)^*b+\alpha^*g$, so these are simplicial
identifications, not just degreewise bijections.

Translation by the zero simplex identifies $k[G]_1$ with
$V=\ker(k[G]\to k)$ as simplicial sets. The simplicial splitting
$k[G]=k[0]\oplus V$ identifies the homology of $N(V)$ with
the reduced $k$-homology of $G$. It vanishes in every degree,
including degree zero. Here $k[G]$ is the free vector space on
the underlying simplicial set, not $G\otimes k$.

We spell out the resulting boundary-filling property. Given a
compatible boundary $x_i\in V_{n-1}$, start with $y=0$ and,
for $i=n,n-1,\ldots,1$, replace
\[
 y\quad\text{by}\quad y+s_{i-1}(x_i-d_i y).
\]
The simplicial identities show that this corrects face $i$ and
preserves each already corrected higher face. The remaining
defect $w=x_0-d_0y$ lies in $N_{n-1}(V)$ and is a $d_0$-cycle.
Acyclicity gives $z\in N_n(V)$ with $d_0z=w$; then $y+z$
fills the boundary. For $n=1$, degree-zero acyclicity is exactly
what is required; the empty boundary in dimension zero is filled
by zero. Every element used is still a finite linear combination.

The simplexwise trivialization transfers this lifting property
to $D\to K$. Inductively lift the nondegenerate simplices of
$K$, extending the lifts of their boundaries, and use degeneracy
maps on degenerate simplices. Uniqueness of the nondegenerate
presentation makes the choices a simplicial section $s:K\to D$.
Its values are the required affine primitives.
\end{proof}

\begin{proposition}[Weighted primitive descent]\label{prop-col-primitive-descent}
If the affine primitives of Proposition
\ref{prop-col-affine-primitives} exist over $k$, then
$\mathcal A_r(\Lambda)$ is $k$-exact.
\end{proposition}
\begin{proof}
Let $p:\mathcal B_{r-1}(\Lambda)\to\mathcal A_r(\Lambda)$ take
the coboundary. For a diagram $V$ on the latter category,
the comparison $\colim p^*V\to\colim V$ has a section:
send the class of $v\in V(S,c)$ to
$\sum_b a_b[v]_{(S,b)}$, using the weights in $s(c)$.
The classes agree on each relation by restriction compatibility;
their images add to $[v]$ by augmentation. This section is natural
in $V$, so colimit carries injections to retracts of injections
by Lemma~\ref{lem-col-cochain-exact}. Only compatibility with
increasing injections is needed here.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-col-coefficients}]
Propositions~\ref{prop-col-cocycle-homotopy} and
\ref{prop-col-cocycle-necessary} give the space and all
necessary field and integral conditions. For $\Lambda=0$
the cochain and cocycle categories agree. In the stated field
cases, Lemma~\ref{lem-col-cocycle-acyclic} with $m=r-1$
and Propositions~\ref{prop-col-affine-primitives} and
\ref{prop-col-primitive-descent} give the converses.

For a commutative ring, \citet[Proposition~6.5, pp.~14--15]{Binary}
shows that exactness holds exactly when the category is $\F_p$-exact
for every prime $p$ that is not a unit and, in characteristic zero,
also $\Q$-exact. Let $R$ be arbitrary, with centre $Z$. Restriction
of scalars along a unital homomorphism is exact and faithful and
commutes with colimits, so $Z$-exactness implies $R$-exactness.
Conversely, suppose the category is $R$-exact. If a prime $p$ is not
a unit of $R$, then $R/pR\neq0$, since $p$ is central. Restriction
along $R\to R/pR$ gives $R/pR$-exactness, and the functor
$R/pR\otimes_{\F_p}-$, which preserves and detects injections and
commutes with colimits, gives $\F_p$-exactness. In characteristic
zero $R\otimes_{\Z}\Q\neq0$, and the same argument gives
$\Q$-exactness. A prime is a unit of $Z$ exactly when it is a unit
of $R$, since every inverse of a central element is central, and
$Z$ has the characteristic of $R$. Hence $R$-exactness,
$Z$-exactness and the two stated conditions are equivalent,
including for noncommutative rings. The same argument is
Proposition~7.1 of the companion paper \emph{Every exactness profile
occurs for colimits over a totally aspherical category}.
\end{proof}

\section{A finite witness for bad primes}

Here one can see both the averaging and the obstruction
with no homology. The alternating sum of one primitive recovers
the prescribed cocycle on any block. Two different block values
are incompatible with a common face marginal.

\begin{proposition}[Finite coefficients and a uniform obstruction]
\label{prop-col-finite-cocycle-obstruction}
If $\Lambda$ is finite of order $m$, then
$\mathcal A_r(\Lambda)$ is $R$-exact, for a nonzero unital ring
$R$, if and only if $m$ is a unit of $R$.
For a prime $p\mid m$, a family of $2(r+1)$ face embeddings detects
failure over every ring in which $p$ is not a unit.
\end{proposition}
\begin{proof}
Put $A=\mathcal A_r(\Lambda)$. For $m$ invertible the weights
of the descent proof can be taken uniform: each primitive set
has size a power of $m$ and restrictions have equal fibers.
The same retract works with central weights in $R$.
Compare \citet[Theorem~1.3]{PriorAmen}.

Conversely, exactness would give an augmentation-one
$R$-linear combination of embeddings out of the common target
of any finite parallel family, into some one object, with
identical right composites along the family. Compare
\citet[Proposition~2.4]{PriorAmen} for commutative rings.
For arbitrary $R$ take the kernel of
\[
 R[A(Q,-)]\to R[A(P,-)]^k,\quad
 t\longmapsto(ta_i-ta_0)_{i=1}^k
\]
for the given $a_0,\ldots,a_k:P\to Q$. On colimits the map is
zero by the representable augmentations. Exactness therefore
lifts $1$ from the colimit of the kernel; move finitely many
representatives to a common target by joint embedding and add.
To apply this test let $p$ be a prime dividing $m$. Choose $\chi:\Lambda\to\F_p$
and $\lambda\in\Lambda$ with $\chi(\lambda)=1$; such a
choice exists because $\Lambda/p\Lambda\ne0$.
Let $Q=\{0<\cdots<2r+1\}$, let $b_Q$ have value
$\lambda$ on $(1,\ldots,r)$ and zero elsewhere, and put
$c_Q=\delta b_Q$. The cocycle evaluates to $\lambda$ on
$(0,\ldots,r)$ and to zero on $(r+1,\ldots,2r+1)$.
Let $P$ have $r$ ordered vertices and its necessarily zero
$r$-cocycle. Use all $r+1$ faces of each displayed block
as the family $P\to Q$.

For any target $T$, choose a primitive $b_T$ of its cocycle.
The function sending $h:P\to T$ to $\chi(h^*b_T)$ has
values in $\F_p$, and hence in the central copy of $\F_p$
in $R/pR$. The alternating sum of its restrictions over
the first block, evaluated on any $g:Q\to T$, is $1$;
over the second block it is $0$. If all the marginals of
an $R$-linear sum of such $g$ were equal, subtraction of
the two alternating sums would give augmentation zero
in $R/pR$. Thus augmentation one is impossible when
$R/pR\ne0$. Since $p$ is central, $R/pR=0$ is equivalent
to invertibility of $p$. If $m$ is not a unit, some prime
divisor $p$ of $m$ is not a unit, completing the proof.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote this paper. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}